\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\si}{\sigma}
\newcommand{\de}{\delta}
\newcommand{\ro}{\rho}
\newcommand{\tht}{\theta}
\newcommand{\ph}{\varphi}
\newcommand{\edet}{e^{\mathrm{det}}}
\newcommand{\eran}{e^{\mathrm{ran}}}
\newcommand{\enon}{e^{\mathrm{non}}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\BD}{B(D)}
\newcommand{\UB}{U}
\newcommand{\TV}{\mathrm{TV}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\sd}{sd}
\DeclareMathOperator{\spn}{span}
\allowdisplaybreaks[1]
\title{Randomized computation of a supremum:\\ the conjectured lower bound holds for nonadaptive algorithms,\\ with partial bounds for adaptive ones}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be a convex and symmetric class of bounded functions on a set. We want to compute $\sup f$ for an unknown $f\in F$ from $n$ function values, or $n$ other linear measurements, with a randomized algorithm. Let $b_k(F)$ be the Bernstein widths of $F$ in the sup norm. Conjecture 1.4 of arXiv:2611.37642 states that the worst-case expected error is at least $c\,n^{-1/2}b_{Cn}(F)$ with absolute constants $c>0$ and $C$, also for adaptive algorithms. That paper proves the lower bound $b_{4n-1}(F)/(700n)$ for $n\ge50$. We prove the lower bound $1.7\cdot10^{-6}n^{-1/2}b_{4n-1}(F)$ for all nonadaptive algorithms and all $n\ge1$. So the best deterministic error with $8n-1$ function values is at most $2\cdot10^7n^{3/2}$ times the error of any nonadaptive randomized algorithm with $n$. For adaptive algorithms the conjecture stays open. For them we prove the lower bound $10^{-6}n^{-1/2}b_m(F)$ for $m\ge1.6\cdot10^6n^{5/3}$; for $m\ge C'n^2$ with an absolute constant $C'$ such a bound follows from standard tools. We also show that the best deterministic error with $m\ge1.6\cdot10^6n^{5/3}$ function values is at most $1.5\cdot10^{11}n^{11/6}$ times the best adaptive randomized error with $n$. The exponent $2$ was known, already for $m=8n-1$ and $n\ge50$, and we do not improve it for $m$ between $8n$ and the order $n^{5/3}$. A routine argument gives the conjectured bound for adaptive algorithms for special classes, with constants that depend on the class, for example if the Bernstein balls have almost Euclidean sections of proportional dimension. The proof for nonadaptive algorithms uses a Gaussian input in $\ell$-position. For adaptive algorithms the position is chosen for the given algorithm by a fixed-point argument and combined with a revealment inequality. The constants are not optimised.
\end{abstract}

\section{Introduction}

Let $D$ be a nonempty set and $\BD$ the space of bounded real functions on $D$ with the norm $\norm f_\infty=\sup_D\abs f$. Let $F\subset\BD$ be nonempty, convex and symmetric ($-f\in F$ for $f\in F$). We want to compute
\[S(f)=\sup_{x\in D}f(x)\qquad\text{or}\qquad N(f)=\norm f_\infty\]
for an unknown $f\in F$. An algorithm observes $n$ function values of $f$, or more generally $n$ values of linear functionals of $f$, and returns a number. It is \emph{adaptive} if each functional may depend on the values seen before, and \emph{nonadaptive} if all functionals are chosen before the first value is seen. A randomized algorithm is a measurable family $(A_\omega)$ of such algorithms with a random index $\omega$. Its error for $T\in\{S,N\}$ is $\sup_{f\in F}\E_\omega\abs{T(f)-A_\omega(f)}$. Let $\edet_n(T,F)$ and $\eran_n(T,F)$ be the infima of the worst-case errors of deterministic and of randomized algorithms; both may be adaptive. Let $\enon_n(T,F)$ be the infimum of the errors of nonadaptive randomized algorithms. We follow the definitions of \cite{K}. All our lower bounds hold for arbitrary linear measurements, and so in particular for function values. The errors may be $\infty$ if $F$ is unbounded, and all inequalities are understood in $[0,\infty]$.

For $k\ge0$ the \emph{Bernstein width} is
\[b_k(F)=\sup\bigl\{\lambda\ge0:\ \lambda(\UB\cap V)\subset F\ \text{for some subspace}\ V\subset\BD\ \text{with}\ \dim V=k+1\bigr\},\]
where $\UB$ is the unit ball of $\BD$, and $b_k(F)=0$ if there is no such subspace. It is nonincreasing in $k$. We also use the radius of information $\ro_n(F)$. This is the infimum over $x_1,\dots,x_n\in D$ of $\sup\{\norm h_\infty:h\in F,\ h(x_1)=\dots=h(x_n)=0\}$.

\subsection*{The question}
Conjecture 1.4 of \cite{K} states that there are absolute constants $c>0$ and $C\in\mathbb N$ with
\begin{equation}\label{conj}
\eran_n(S,F)\ \ge\ \frac c{\sqrt n}\,b_{Cn}(F)\qquad\text{for all nonempty, convex and symmetric }F\text{ and all }n\ge1 .
\end{equation}
The source adds that, for the comparison of deterministic and randomized errors, additional logarithmic factors, or an index $m(n)=n^{1+o(1)}$ in place of $Cn$, ``would be just as interesting''. The conjecture would show that randomization gains at most a factor of order $n^{3/2}$, and this would be optimal up to a logarithm.

\subsection*{What was known}
The following is from \cite{K}.
\begin{itemize}
\item \emph{Theorem 1.3}: for all $F$,
\begin{equation}\label{K13}
\edet_{8n-1}(S,F)\le32\,n\,b_{4n-1}(F)\quad(n\ge1),\qquad \eran_n(S,F)\ge\frac{b_{4n-1}(F)}{700\,n}\quad(n\ge50).
\end{equation}
The second bound holds for adaptive algorithms and linear measurements. Its proof uses a uniform prior on a ball with a random scale, and Remark 4.4 there shows that this prior cannot give more than order $1/n$.
\item \emph{Theorem 1.1}: $\edet_{8n-1}(S,F)\le22400\,n^2\,\eran_n(S,F)$ for $n\ge50$.
\item \emph{Theorem 1.2}: for all $m,n\ge1$ there is a class $F$ with $\edet_m(S,F)\ge c\,n^{3/2}\,\eran_n(S,F)/\log(n+1)$, with an absolute constant $c>0$.
\item \emph{Remark 5.8(2)}: for the class of linear functions $x\mapsto\ip x\xi$ on $[-1,1]^d$ with $\norm\xi_1\le1$ we have $b_k(F)=1$ for $k<d$, and a nonadaptive randomized algorithm has error at most $10\,n^{-1/2}$. So the factor $n^{-1/2}$ in \eqref{conj} cannot be improved, also not for nonadaptive algorithms.
\item \emph{Remark 4.6}: for uniform approximation, a linear problem, Bernstein widths bound the error of randomized algorithms from below without loss in $n$.
\end{itemize}
No case of the lower bound with the factor $n^{-1/2}$ is stated as proved in \cite{K}, also not for nonadaptive algorithms.

\subsection*{Results}

\begin{theorem}[nonadaptive algorithms]\label{A}
For all nonempty, convex and symmetric $F\subset\BD$ and all $n\ge1$
\[\enon_n(N,F)\ge\frac{5\cdot10^{-6}}{\sqrt n}\,b_{2n-1}(F),\qquad \enon_n(S,F)\ge\frac{1.7\cdot10^{-6}}{\sqrt n}\,b_{4n-1}(F).\]
So \eqref{conj} holds with $\enon_n$ in place of $\eran_n$ and $C=4$. Moreover,
\[\edet_{8n-1}(S,F)\le2\cdot10^7\,n^{3/2}\,\enon_n(S,F).\]
\end{theorem}
\noindent\emph{Already known:} the bounds with $1/n$ in place of $n^{-1/2}$ and $n^2$ in place of $n^{3/2}$, for $S$ and $n\ge50$ by \eqref{K13}, and for $N$ and $n\ge100$ by Lemma 4.5 of \cite{K}; they hold for adaptive algorithms too and have better constants. With $b_m$, $m\ge Cn^2$, in place of $b_{4n-1}$ the lower bound follows from standard tools, also for adaptive algorithms (Proposition \ref{P0}). For the classes of Theorem \ref{D} it follows from a routine argument. The tools of the proof are classical: the $\ell$-position of a norm, and the comparison of a Gaussian vector with a slightly enlarged one. New, to our knowledge, is the factor $n^{-1/2}$ at an index of order $n$ for all classes, and with it the exponent $3/2$. We do not claim that the exponent $3/2$ is attained by nonadaptive algorithms: the algorithm behind Theorem 1.2 of \cite{K} is adaptive in its last step, and for nonadaptive ones Remark 5.8(1) there gives a gain of order $n/\log n$.

\begin{theorem}[adaptive algorithms, larger index]\label{B}
Let $F\subset\BD$ be nonempty, convex and symmetric, $n\ge1$ and $L=\lceil5\cdot10^5n^{5/3}\rceil$. Then
\[\eran_n(N,F)\ge\frac{3\cdot10^{-6}}{\sqrt n}\,b_{L-1}(F),\qquad \eran_n(S,F)\ge\frac{10^{-6}}{\sqrt n}\,b_m(F)\quad\text{for all integers }m\ge1.6\cdot10^6n^{5/3}.\]
\end{theorem}
\noindent This is the conjectured factor at a larger index. \emph{It does not prove \eqref{conj}}, also not with an index $n^{1+o(1)}$.

\noindent\emph{Already known:} the same bound for $m\ge Cn^2$ follows from standard tools, with a prior that does not depend on the algorithm (Proposition \ref{P0}). So the content of Theorem \ref{B} is the step from $n^2$ to $n^{5/3}$. By \eqref{K13}, $\eran_n(S,F)\ge b_{4n-1}(F)/(700n)$, and this is better than Theorem \ref{B} if $b_m(F)$ is much smaller than $b_{4n-1}(F)$. Hidden spikes, Gaussian concentration and the scaling argument are known tools. Lemma \ref{reveal} is a Gaussian form, with adaptive linear queries, of the revealment theorem for Boolean functions \cite{SS}, with the same proof.
New, to our knowledge, are the index $n^{5/3}$ and the position adapted to the algorithm (Lemma \ref{pos}), apart from a possible overlap with \cite{zen}, see the end of this section.

\begin{theorem}[gain of randomization, adaptive algorithms, with oversampling]\label{C}
For all nonempty, convex and symmetric $F\subset\BD$, all $n\ge1$ and all integers $m\ge1.6\cdot10^6\,n^{5/3}$
\[\edet_m(S,F)\le\ro_m(F)\le1.5\cdot10^{11}\,n^{11/6}\,\eran_n(S,F).\]
\end{theorem}
\noindent\emph{Already known:} the exponent $2$, already for $m\ge8n-1$ and $n\ge50$, with a much better constant (Theorem 1.1 of \cite{K}). \emph{For $m$ between $8n$ and the order $n^{5/3}$ we do not improve it.} The first inequality is Proposition 2.2 of \cite{K}. Theorem \ref{C} does not follow from Theorem \ref{B}: together with Proposition 3.1 of \cite{K}, which bounds $\ro_{2M-1}(F)$ by $8M\,b_M(F)$, Theorem \ref{B} gives only the exponent $\frac53+\frac12=\frac{13}6$.
New, to our knowledge and with the same reservation about \cite{zen}, is the exponent $\frac{11}6$ for $m\ge1.6\cdot10^6n^{5/3}$. As Theorem 1.2 of \cite{K} holds for every $m$, the best exponent under this oversampling lies in $[\frac32,\frac{11}6]$, up to the logarithm in that theorem; before it was $[\frac32,2]$.

\begin{theorem}[adaptive algorithms, special classes]\label{D}
Let $F\subset\BD$ be nonempty, convex and symmetric and $n\ge1$. Let $V\subset\BD$ be a subspace of finite dimension and $\lambda>0$ with $\lambda(\UB\cap V)\subset F$. Let $X$ be a centred Gaussian vector in $V$ with
\begin{equation}\label{varcond}
\E\norm X_\infty>0\qquad\text{and}\qquad\Var\norm X_\infty\le\frac{(\E\norm X_\infty)^2}{1600\,n}.
\end{equation}
Then $\eran_n(N,F)\ge\lambda/(500\sqrt n)$. If \eqref{varcond} holds with $3200\,n$ in place of $1600\,n$, then $\eran_n(S,F)\ge\lambda/(1500\sqrt n)$.

Condition \eqref{varcond} can be satisfied if $(V,\norm\cdot_\infty)$ has Banach--Mazur distance at most $d$ to a Euclidean space and $\dim V\ge1600\,d^2n+1$, and with $3200\,n$ in place of $1600\,n$ if $\dim V\ge3200\,d^2n+1$.
\end{theorem}
\noindent\emph{Already known:} the argument is a routine scaling test under a Gaussian prior, and we claim no novelty for it. We state the theorem because it gives the bound in \eqref{conj}, for adaptive algorithms and at an index of order $n$, for many classes (Section \ref{sec:cons}). The source \cite{K} does not state these cases.

\begin{corollary}[finding a maximizer]\label{opt}
Let $\OPT$ be the problem of finding a point $\hat x\in D$ with small residual $S(f)-f(\hat x)$ from $n$ function values, with the error numbers of \cite{K}. For all nonempty, convex and symmetric $F$ and all integers $m\ge1.6\cdot10^6\,n^{5/3}$
\begin{align*}
\edet_m(\OPT,F)&\le3\cdot10^{11}\,n^{11/6}\,\eran_{n-1}(\OPT,F)\qquad(n\ge2),\\
\eran_m(\OPT,F)&\le3\cdot10^{11}\,n^{11/6}\,\eran_n(S,F)\qquad\quad\ \ (n\ge1).
\end{align*}
\end{corollary}
\noindent\emph{Already known:} both bounds with exponent $2$ and index $8n-1$, for $n\ge50$ (Corollary 6.2 and Theorem 6.5(a) of \cite{K}). The step from $S$ to $\OPT$ is Proposition 6.1 of \cite{K}. So the upper bounds in Open Problems 7.4 and 7.5 of \cite{K} go from exponent $2$ to $\frac{11}6$, but only under the larger oversampling. The lower end $\frac32$ is not known for $\OPT$: the gains shown in \cite{K} are of order $n/\log n$. Theorem \ref{A} does not transfer to $\OPT$ in this way, since the additional function value at the returned point is an adaptive measurement.

\subsection*{Idea of the proofs}
\emph{Nonadaptive.} We choose a Gaussian input in a position in which every direction contributes equally to the norm. Then half of the norm sits in the part that the $n$ measurements do not see, if the dimension is $2n$. Enlarging this part by a factor $1+c/\sqrt n$ is statistically almost invisible, but it changes the norm by a relative amount of order $1/\sqrt n$.

\emph{Adaptive.} An adaptive rule can look for the directions that matter most. So we choose the position of the Gaussian input for the given algorithm, by a fixed-point argument: directions which the algorithm reads too often get almost no variance, and all others are rarely read. Then there are two cases. Either a large hidden spike in a rarely read direction escapes the algorithm, or the norm is concentrated enough for the scaling argument.

\subsection*{Limits}
\begin{itemize}
\item \emph{Conjecture 1.4 of \cite{K} for adaptive algorithms stays open}, also with the index $n^{1+o(1)}$. The index $n^{5/3}$ is the limit of our proof (Section \ref{sec:open}).
\item All statements are about orders of growth. The constants are not optimised. For $n\ge50$, where the bounds of \cite{K} are stated, the factor $1.7\cdot10^{-6}n^{-1/2}$ in Theorem \ref{A} is larger than $1/(700n)$ only for $n>7\cdot10^5$, the factor $10^{-6}n^{-1/2}$ in Theorem \ref{B} (at a larger index) only for $n>2\cdot10^6$, and $1.5\cdot10^{11}n^{11/6}$ is smaller than $22400\,n^2$ only for $n>9\cdot10^{40}$.
\end{itemize}

\subsection*{How far the cited work was read}
We read \cite{K} in full. Of \cite{M} we read the introduction and the main theorems. It asks how many linear measurements with Gaussian noise are needed to estimate $\max_x\ip x\theta$, also for adaptive rules, and notes that results for exact measurements do not give its rates. We found no statement on exact measurements there that overlaps with ours.
Of \cite{zen} only the abstract was seen; it concerns adaptive measurements and finite sets of linear functions, and an overlap with our results for adaptive algorithms cannot be excluded.
In the literature on sketching one asks how many linear measurements determine a given norm up to a constant factor or a factor $1\pm\eps$, for example in \cite{AKR} and \cite{Y}, of which we read only the abstracts. These questions concern relative accuracy, for single norms or families of norms. Our bounds concern an additive error of order $n^{-1/2}$ on the unit ball, for every norm. For the Euclidean norm this order is standard.

The theorems quoted from \cite{SS} and \cite{FLM} are standard, and we did not read their texts again; \cite{SS} is not used in a proof, and \cite{FLM} only for one class of examples. Zenodo was searched only through the index OpenAlex.

\section{Tools}\label{sec:tools}

Throughout, $\abs\cdot$ is the Euclidean norm, $\xi$ a standard Gaussian vector and $\Phi$ the distribution function of $\NN(0,1)$.

\subsection*{Reduction to a norm on $\R^L$}
Let $V\subset\BD$ have the basis $f_1,\dots,f_L$, and put $p(x)=\norm{\sum_jx_jf_j}_\infty$, a norm on $\R^L$. A linear measurement of $\sum_jx_jf_j$ is a linear measurement of $x$. Let $(A_\omega)$ be a randomized algorithm for $N$ on $F$ with error $e<\infty$, and let $c>0$. The rule $x\mapsto cA_\omega(x/c)$ is a randomized algorithm for $p$ with
\begin{equation}\label{T1}
\E_\omega\abs{p(x)-cA_\omega(x/c)}\le c\,e\qquad\text{for every }x\text{ with }\textstyle\sum_j(x_j/c)f_j\in F.
\end{equation}
If $\lambda(\UB\cap V)\subset F$, this covers all $x$ with $p(x)\le c\lambda$. We write $\ph$ for the output of the rule. To pass from $N$ to $S$ we use Lemma 2.5 of \cite{K}:
\begin{equation}\label{StoN}
\eran_{2n}(N,F)\le2\,\eran_n(S,F).
\end{equation}
Its proof runs the algorithm on $f$ and on $-f$. So nonadaptive algorithms stay nonadaptive, and \eqref{StoN} also holds for $\enon$.

\subsection*{The form of a rule}
Let $n<L$. As in Section 4.1 of \cite{K} we may assume, for each fixed $\omega$, that the measurement vectors $r_1,r_2(y_1),\dots,r_n(y_1,\dots,y_{n-1})$ are orthonormal for every sequence $y$ of observed values. They are the rows of a matrix $R=R^\omega(y)$, and as a function of $(\omega,y)$ this matrix belongs to the rule and does not depend on the law of the input.

Let the input be $x=u\xi$ with an invertible matrix $u$. Then $\ip{r_j}{u\xi}=\ip{u^{\top}r_j}\xi$. The Gram--Schmidt procedure, applied to $u^\top r_1,u^\top r_2,\dots$, gives orthonormal vectors $q_1,\dots,q_n$, where $q_j$ is a function of $\omega$ and the earlier data, and the same information is contained in
\[z_j=\ip{q_j}\xi,\qquad j=1,\dots,n .\]
Let $P=P_{\omega,y}$ be the orthogonal projection onto $\spn(q_1,\dots,q_n)$. Put $a=P\xi$ and $h=\xi-a$. \emph{Given the data}, which here and below means given $\omega$ and the observed values, $a$ and $P$ are fixed and $h$ is a standard Gaussian vector on the range of $I-P$ (Lemma 4.1 of \cite{K}).

\subsection*{Two changes of the input that are hard to see}
Let $\TV$ be the total variation distance between the laws of ($\omega$, data, output) for two inputs. We use the chain rule for the relative entropy and Pinsker's inequality $\TV\le(\frac12\,\text{relative entropy})^{1/2}$.

\emph{Scaling.} Replace $x$ by $(1+\eta)x$ with $\eta>0$. Given the past, $z_j$ then has the law $\NN(0,(1+\eta)^2)$ instead of $\NN(0,1)$. The relative entropy is $\eta+\frac12\eta^2-\log(1+\eta)\le\eta^2$ for each $j$. So
\begin{equation}\label{scale}
\TV\le\eta\sqrt{n/2}.
\end{equation}

\emph{Spike.} Replace $x$ by $x+s\,uv$ with a fixed unit vector $v$ and $s>0$. Given the past, $z_j$ has the law $\NN(s\ip{q_j}v,1)$ instead of $\NN(0,1)$. The relative entropy of the unchanged run with respect to the changed one is $\frac{s^2}2\E\sum_j\ip{q_j}v^2=\frac{s^2}2\E\abs{Pv}^2$, where $\E$ is over $\omega$ and the run on the unchanged $x$. So
\begin{equation}\label{spike}
\TV\le\frac s2\bigl(\E\abs{Pv}^2\bigr)^{1/2}.
\end{equation}

\subsection*{Norms of Gaussian vectors}
Let $X=u\xi$ be a centred Gaussian vector with $X\ne0$, $m$ a median of $p(X)$, and $\si$ the supremum of the standard deviations of $\ip bX$ over all $b$ with dual norm $p^*(b)\le1$. By duality $\si=\max\{p(uv):\abs v=1\}$, and this is the Lipschitz constant of $\xi\mapsto p(u\xi)$. The following facts are standard.
\begin{align}
&\si\le m/0.6744, \label{g1}\\
&\PP(p(X)>m+t\si)\le1-\Phi(t)\quad(t\ge0), \label{g2}\\
&\E p(X)\le m+0.4\,\si\le1.6\,m, \label{g3}\\
&\si\le\sqrt{\pi/2}\;\E p(X),\qquad \Var p(X)\le\si^2, \label{g4}\\
&\PP(p(X)>\E p(X)+t\si)\le e^{-t^2/2}\quad(t\ge0). \label{g5}
\end{align}
For \eqref{g1}: if $b$ attains $\si$, then $\frac12\le\PP(p(X)\le m)\le\PP(\abs{\ip bX}\le m)=\PP(\si\abs{\NN(0,1)}\le m)$. The bounds \eqref{g2} and \eqref{g5} are Gaussian concentration for Lipschitz functions. For \eqref{g3}, integrate \eqref{g2}: $\int_0^\infty(1-\Phi(t))\,dt=(2\pi)^{-1/2}<0.4$, and $1+0.4/0.6744<1.6$. The first part of \eqref{g4} follows from $\si\sqrt{2/\pi}=\E\abs{\ip bX}\le\E p(X)$, the second is the Poincar\'e inequality.

\section{Proof of Theorem \ref{A}}

Let $M=2n$. We may assume $b_{2n-1}(F)>0$ and $\enon_n(N,F)<\infty$. Let $\lambda>0$ and $V\subset\BD$ with $\dim V=M$ and $\lambda(\UB\cap V)\subset F$, and let $p$ be the norm on $\R^M$ from Section \ref{sec:tools}.

\emph{Step 1: position.} This is the classical $\ell$-position; we include the short argument. The map $u\mapsto\E p(u\xi)$ is a norm on the $M\times M$ matrices. So $\abs{\det u}$ has a maximum on the compact set $\{\E p(u\xi)\le1\}$, and at a maximizer $\det u\ne0$ and $\E p(u\xi)=1$. We change the basis of $V$ so that $u=I$. Then $\E p(\xi)=1$. As a norm, $p$ is Lipschitz and differentiable almost everywhere; let $g=\nabla p(\xi)$. For a fixed matrix $v$ put $\psi(t)=\E p((I+tv)\xi)$. By dominated convergence $\psi'(0)=\E\ip g{v\xi}$. By maximality and homogeneity, $\det(I+tv)\le\psi(t)^M$ for small $t$ of both signs, with equality at $t=0$. Comparing the derivatives at $t=0$, we get
\begin{equation}\label{trace}
\E\ip g{v\xi}=\frac{\tr v}M\qquad\text{for every fixed matrix }v.
\end{equation}
This position does not depend on the algorithm.

\emph{Step 2: setting.} Let $(A_\omega)$ be a nonadaptive randomized algorithm for $N$ on $F$ with $n$ linear measurements and error $e<\infty$. We use the rule in \eqref{T1} with $c=6/\lambda$. With $\eps=6e/\lambda$ it satisfies
\begin{equation}\label{epsA}
\E_\omega\abs{p(x)-\ph}\le\eps\qquad\text{for every }x\text{ with }p(x)\le6 .
\end{equation}
Let the input be $x=\xi$. Fix $\omega$. As the rule is nonadaptive, $P$ is fixed, and adding measurements we may assume that it has rank $n$. By \eqref{trace} with $v=I-P$,
\begin{equation}\label{halfA}
\E\ip gh=\frac{M-n}M=\frac12 .
\end{equation}
Let $\alpha=\PP(p(\xi)>6)$. By \eqref{g4}, $\si\le\sqrt{\pi/2}<1.2534$, and \eqref{g5} gives $\alpha\le\exp(-\frac12(5/1.2534)^2)<3.6\cdot10^{-4}$.

Put
\[t=0.04405,\qquad \eta=t/\sqrt n,\qquad w=0.0498\,\eta,\qquad \xi'=a+(1+\eta)h .\]
Given $a$, the law of $\xi'$ has relative entropy at most $n\eta^2$ with respect to that of $\xi$, since $h$ has dimension $n$. So the distance in total variation is at most $\eta\sqrt{n/2}\le0.7072\,t$. The output $\ph$ depends on $\omega$ and $a$ only, so it is the same for $\xi$ and $\xi'$. Let $\mathcal B$ be the event that $\abs{p(\xi)-\ph}>w$ or $\abs{p(\xi')-\ph}>w$. By \eqref{epsA} and Markov's inequality the first has probability at most $\alpha+\eps/w$. The second is the same event for $\xi'$ in place of $\xi$. Averaging over $\omega$, we get
\begin{equation}\label{bad}
\PP(\mathcal B)\le2\Bigl(\alpha+\frac\eps w\Bigr)+0.7072\,t .
\end{equation}

\emph{Step 3: convexity.} As $p$ is convex and $\xi'=\xi+\eta h$, outside $\mathcal B$
\[\eta\ip gh\le p(\xi')-p(\xi)\le2w .\]
On $\mathcal B$ we use $\abs{\ip gh}\le p(h)$, which holds since $p^*(g)\le1$. Here $a$ and $h$ are independent for fixed $\omega$ and $\E a=0$, so Jensen's inequality and \eqref{g4} give
\[\E p(h)^2\le\E p(\xi)^2=1+\Var p(\xi)\le1+\frac\pi2<1.6034^2 .\]
With \eqref{halfA} and the Cauchy--Schwarz inequality,
\begin{equation}\label{key}
\frac12=\E\ip gh\le\frac{2w}\eta+1.6034\,\PP(\mathcal B)^{1/2}.
\end{equation}

\emph{Step 4: constants.} Since $2w/\eta=0.0996$, \eqref{key} gives $\PP(\mathcal B)^{1/2}\ge0.4004/1.6034>0.2497$ and $\PP(\mathcal B)>0.0623$. Moreover $0.7072\,t<0.0312$ and $2\alpha<0.0008$. So by \eqref{bad}
\[\frac\eps w\ge\frac{0.0623-0.0312-0.0008}2>0.0151,\qquad \eps\ge\frac{0.0151\cdot0.0498\cdot0.04405}{\sqrt n}>\frac{3.3\cdot10^{-5}}{\sqrt n},\]
and $e=\eps\lambda/6>5\cdot10^{-6}\lambda/\sqrt n$. Taking the supremum over $\lambda$, we get the bound for $N$. All steps hold for $n=1$.

\emph{Step 5: from $N$ to $S$.} By \eqref{StoN} for nonadaptive algorithms,
\[\enon_n(S,F)\ge\tfrac12\enon_{2n}(N,F)\ge\frac{5\cdot10^{-6}}{2\sqrt{2n}}\,b_{4n-1}(F)\ge\frac{1.7\cdot10^{-6}}{\sqrt n}\,b_{4n-1}(F).\]
With the first part of \eqref{K13} and $32/(1.7\cdot10^{-6})<2\cdot10^7$ this gives the bound for $\edet_{8n-1}(S,F)$. As $b_{4n-1}\ge b_{4n}$, \eqref{conj} holds for $\enon_n$ with $C=4$.\qed

\section{Two lemmas for adaptive algorithms}

Fix a norm $p$ on $\R^L$ with $L>2n$, a randomized rule with $n$ adaptive linear measurements, and put $\tht=2n/L$. For $0<\de<1$ let
\[\KK_\de=\{Q\in\R^{L\times L}\text{ symmetric}:\ \de I\le Q\le I\},\]
and let $c:\KK_\de\to(0,\infty)$ be continuous. For $Q\in\KK_\de$ let $x=Q^{1/2}\xi$, run the rule on $x/c(Q)$, and put
\[\Pi(Q)=\E P_{\omega,y},\]
with $P$ from Section \ref{sec:tools} for $u=Q^{1/2}$. The factor $1/c(Q)$ does not change $P$ as a function of $(\omega,y)$, only the law of $y$. The matrix $\Pi(Q)$ is symmetric with $0\le\Pi(Q)\le I$ and $\tr\Pi(Q)=n$. For a unit vector $v$, $\ip v{\Pi(Q)v}=\E\abs{Pv}^2$ measures how much the rule reads the direction $v$.

\begin{lemma}[position adapted to the algorithm]\label{pos}
There is $Q\in\KK_\de$ that commutes with $\Pi=\Pi(Q)$, and an orthogonal splitting $\R^L=V_+\oplus V_0\oplus V_-$ into common invariant subspaces, such that
\begin{itemize}
\item $Q=I$ and $\Pi<\tht I$ on $V_+$,\quad $\Pi=\tht I$ on $V_0$,\quad $Q=\de I$ and $\Pi>\tht I$ on $V_-$;
\item $\dim V_+\ge L/2$.
\end{itemize}
In particular, with $E=V_+\oplus V_0$ and $Z=V_-$, we have $\ip v{\Pi v}\le\tht\abs v^2$ for $v\in E$, and $x=x_E+x_Z$ with independent parts $x_E\in E$ and $x_Z\in Z$.
\end{lemma}

\begin{proof}
\emph{$\Pi$ is continuous on $\KK_\de$.} With $R=R^\omega(y)$ and $B=RQ^{1/2}$ we have $P=B^\top(BB^\top)^{-1}B$. Here $R$ does not depend on $Q$; only $B$ and the density of $y$ do. The rule is run on a vector with law $\NN(0,Q')$, $Q'=Q/c(Q)^2$. By Lemma 4.1 of \cite{K}, for fixed $\omega$ the density of the observed vector at the point $y$ is the integral of the density of $\NN(0,Q')$ over the affine space of all inputs that produce $y$. This is the value at $y$ of the density of $\NN(0,R(y)Q'R(y)^\top)$. For fixed $y$ it is continuous in $Q$. As $Q'$ stays between two positive multiples of $I$ and the rows of $R$ are orthonormal, the density is at most $C\exp(-c'\abs y^2)$ with constants $C,c'>0$ that do not depend on $Q$, $y$ and $\omega$. Also $P$ is continuous in $Q$ for fixed $R$, and bounded. By dominated convergence $\Pi$ is continuous.

\emph{A fixed point.} Put
\[\Psi(Q)=Q^{-1/2}\bigl(\tht I-\Pi(Q)\bigr)Q^{-1/2},\]
a continuous map from the convex compact set $\KK_\de$ to the symmetric matrices. By the theorem of Hartman and Stampacchia, which is Brouwer's theorem for $Q\mapsto\mathrm{proj}_{\KK_\de}(Q+\Psi(Q))$, there is $Q\in\KK_\de$ with
\[\tr(\Psi(Q)Q)=\max_{Q'\in\KK_\de}\tr(\Psi(Q)Q') .\]
Write $\Psi=\Psi(Q)$ and $Q=\de I+(1-\de)T$ with $0\le T\le I$. Then $T$ maximizes $\tr(\Psi T)$ over $0\le T\le I$. Let $V_+$, $V_0$, $V_-$ be the spans of the eigenvectors of $\Psi$ with positive, zero and negative eigenvalues. For a unit eigenvector $v$ with a positive eigenvalue, maximality gives $\ip v{Tv}=1$, so $Tv=v$ as $T\le I$. For a negative eigenvalue it gives $\ip v{Tv}=0$, so $Tv=0$ as $T\ge0$. So $T=I$ on $V_+$ and $T=0$ on $V_-$, and the symmetric matrix $T$ maps $V_0$ to itself. Hence $Q$ and $\Psi$ commute, $\tht I-\Pi=Q^{1/2}\Psi Q^{1/2}=Q\Psi$, and $\Pi=\tht I-Q\Psi$ has the stated properties on the three spaces.

\emph{Dimension.} As $\Pi\ge0$, $n=\tr\Pi\ge\tht(\dim V_0+\dim V_-)$. So $\dim V_0+\dim V_-\le n/\tht=L/2$.

The last statement holds since $Q^{1/2}$ maps $E$ and $Z$ to themselves.
\end{proof}

For a symmetric tensor $T\in(\R^L)^{\otimes k}$ let $I_k(T)$ be the Hermite polynomial of degree $k$ in $\xi$ with $\norm{I_k(T)}_2=\norm T$; its part of highest degree is $\ip T{\xi^{\otimes k}}/\sqrt{k!}$.

\begin{lemma}[low degrees are invisible at small revealment]\label{reveal}
Let $Q$, $E$ and $\Pi$ be as in Lemma \ref{pos}, $k\ge1$, and $H=I_k(T)$ with a symmetric tensor $T\in E^{\otimes k}$. Then
\[\E\bigl(\E[H\mid\omega,\text{data}]\bigr)^2\le k\,\tht\,\norm H_2^2 .\]
\end{lemma}

\begin{proof}
Given the data, $\xi=a+h$ with $h$ standard Gaussian on the range of $I-P$. As a function of $h$, $H$ is a polynomial of degree at most $k$, and its component of Hermite degree $k$ is $I_k((I-P)^{\otimes k}T)$, evaluated at $h$. Since $k\ge1$, this component is orthogonal to the constants, and
\[\E[H^2\mid\omega,\text{data}]\ge\bigl(\E[H\mid\omega,\text{data}]\bigr)^2+\norm{(I-P)^{\otimes k}T}^2 .\]
Let $P_{(i)}$ be $P$ acting in the $i$-th slot. These are commuting projections, so $I-(I-P)^{\otimes k}=I-\prod_i(I-P_{(i)})\le\sum_{i\le k}P_{(i)}$. We take expectations. With $\norm H_2^2=\norm T^2$ and $\E P_{(i)}=\Pi_{(i)}$,
\[\E\bigl(\E[H\mid\omega,\text{data}]\bigr)^2\le\norm T^2-\E\ip T{(I-P)^{\otimes k}T}\le\sum_{i\le k}\ip T{\Pi_{(i)}T}\le k\,\tht\,\norm T^2 .\]
The last step uses $T\in E^{\otimes k}$ and $\ip v{\Pi v}\le\tht\abs v^2$ on $E$.
\end{proof}

\section{The main proposition}

\begin{proposition}\label{main}
Let $L\ge5\cdot10^5n^{5/3}$, $\tht=2n/L$, $s_0=1/(2\sqrt\tht)$, and let $p$ be a norm on $\R^L$. There is $\de\in(0,1)$, depending only on $p$, $n$ and $L$, with the following property. Let a rule and a function $c$ on $\KK_\de$ be given as in Lemma \ref{pos}, let $Q,E,Z$ be as in that lemma, and put
\[x=Q^{1/2}\xi,\qquad m=\text{median of }p(x_E),\qquad \si=\max\{p(Q^{1/2}v):v\in E,\ \abs v=1\}.\]
Let $v\in E$ be a unit vector with $p(Q^{1/2}v)=\si$, and $s\in(0,s_0]$. Let $\ph$ be the (rescaled) output of the rule, and let $G_0\subset\R^L$ be a Borel set with
\[\E_\omega\abs{p(x)-\ph(x)}\le\eps\qquad\text{for every }x\in G_0 .\]
Assume that each of the random vectors $x$, $(1+0.2/\sqrt n)\,x$ and $x+sQ^{1/2}v$ that is used below lies outside $G_0$ with probability at most $1/1000$.
\begin{itemize}
\item[\textup{(a)}] If $s\si\ge20\,m$, then $\eps\ge0.07\,s\si$. (Used: the first and the third vector.)
\item[\textup{(b)}] If $s_0\si\le20\,m$, that is, $\si\le40\sqrt\tht\,m$, then $\eps\ge m/(3000\sqrt n)$. (Used: the first and the second vector.)
\end{itemize}
\end{proposition}

\begin{proof}
\emph{Choice of $\de$.} Let $c_p\abs x\le p(x)\le C_p\abs x$ with $c_p>0$. On $V_+$ we have $Q=I$, and $\dim V_+\ge1$. The part of $x_E$ in $V_+$ is a standard Gaussian vector and is independent of the part in $V_0$. By Anderson's inequality $\PP(p(x_E)\le r)\le\PP(c_p\abs{\NN(0,1)}\le r)$ for $r\ge0$. So $m\ge0.67\,c_p$ for every $\de$ and every rule. Also $\E p(x_Z)\le C_p\sqrt{\de L}$. So we can fix $\de$, depending on $p,n,L$ only, such that
\begin{equation}\label{xz}
\E p(x_Z)\le10^{-6}\,\frac m{\sqrt n}.
\end{equation}

\emph{Part (a).} By \eqref{spike} and Lemma \ref{pos}, $\TV\le\frac s2\ip v{\Pi v}^{1/2}\le\frac{s_0}2\sqrt\tht=\frac14$ for the inputs $x$ and $x+sQ^{1/2}v$. By \eqref{g1} and \eqref{g2}, $\PP(p(x_E)>4m)\le1-\Phi(3\cdot0.6744)<0.022$, and by \eqref{xz} $\PP(p(x_Z)>m)\le10^{-6}$. So, except with probability $0.0221$,
\[p(x)\le5m\le\tfrac14s\si\qquad\text{and}\qquad p(x+sQ^{1/2}v)\ge s\si-5m\ge\tfrac34s\si .\]
Put $\mu=s\si/5$. By Markov's inequality on $G_0$, except with a probability $\gamma\le0.0231+\eps/\mu$ for each of the two inputs, the output is at most $0.45\,s\si$ for $x$ and at least $0.55\,s\si$ for $x+sQ^{1/2}v$. Hence $1-2\gamma\le\TV\le\frac14$. So $\gamma\ge0.375$, $\eps/\mu\ge0.35$ and $\eps\ge0.07\,s\si$.

\emph{Part (b), step 1: $p(x_E)$ is concentrated at scale $m/\sqrt n$.} Put
\begin{gather*}
w=\frac m{20\sqrt n},\qquad \chi(r)=\max\{-w,\min\{w,r-m\}\},\qquad \beta=\PP(\abs{p(x_E)-m}\ge w),\\
G=\chi(p(x_E)),\qquad \widehat G=\chi(\ph),\qquad \kappa=\norm{G-\widehat G}_2 .
\end{gather*} As $\chi$ is $1$-Lipschitz with values in $[-w,w]$,
\begin{equation}\label{k2}
\kappa^2\le2w\,\E\abs{G-\widehat G}\le2w\Bigl(\E p(x_Z)+\eps+\frac{2w}{1000}\Bigr).
\end{equation}
One of the probabilities of $G=w$ and $G=-w$ is at least $\beta/2$, and $G$ is zero or has the other sign with probability at least $\frac12$. Let $G'$ be an independent copy of $G$. Then
\begin{equation}\label{varlow}
\Var G=\tfrac12\E(G-G')^2\ge\frac\beta2\cdot\frac12\cdot w^2=\frac{\beta w^2}4 .
\end{equation}

Let $G_k$ be the part of $G$ of Hermite degree $k$ in $\xi$. As $G$ depends only on the component of $\xi$ in $E$, the tensor of $G_k$ is in $E^{\otimes k}$ and Lemma \ref{reveal} applies. Let
\[J=\Bigl\lfloor\frac1{4\sqrt\tht}\Bigr\rfloor,\qquad G_{\mathrm{low}}=\sum_{1\le k\le J}G_k .\]
Here $\tht\le4\cdot10^{-6}$, so $J\ge1$. The variable $\widehat G$ is a function of $\omega$ and the data. With $\E G_{\mathrm{low}}=0$ and $\mu_G=\E G$,
\begin{align*}
\norm{G_{\mathrm{low}}}_2^2=\E\,G\,G_{\mathrm{low}}
&=\E\bigl[(\widehat G-\mu_G)\,\E[G_{\mathrm{low}}\mid\omega,\text{data}]\bigr]+\E\bigl[(G-\widehat G)G_{\mathrm{low}}\bigr]\\
&\le\norm{\widehat G-\mu_G}_2\sum_{k\le J}\sqrt{k\tht}\,\norm{G_k}_2+\kappa\norm{G_{\mathrm{low}}}_2\\
&\le\bigl(J\sqrt\tht\,\norm{\widehat G-\mu_G}_2+\kappa\bigr)\norm{G_{\mathrm{low}}}_2 ,
\end{align*}
by the Cauchy--Schwarz inequality and $1+2+\dots+J\le J^2$. As $J\sqrt\tht\le\frac14$ and $\norm{\widehat G-\mu_G}_2\le\sd(G)+\kappa$,
\begin{equation}\label{low}
\norm{G_{\mathrm{low}}}_2\le\tfrac14\sd(G)+\tfrac54\kappa .
\end{equation}
For the high degrees we use that $G$ is a $\si$-Lipschitz function of the component of $\xi$ in $E$. So $\sum_kk\norm{G_k}_2^2=\E\abs{\nabla G}^2\le\si^2$, and the degrees above $J$ contribute at most $\si^2/(J+1)\le4\sqrt\tht\,\si^2$ to the variance. Together with \eqref{low},
\[\Var G\le\Bigl(\tfrac14\sd(G)+\tfrac54\kappa\Bigr)^2+4\sqrt\tht\,\si^2\le\tfrac18\Var G+\tfrac{25}8\kappa^2+4\sqrt\tht\,\si^2 ,\]
by $(r_1+r_2)^2\le2r_1^2+2r_2^2$. We multiply by $\frac87$ and get
\begin{equation}\label{varup}
\Var G\le3.6\,\kappa^2+4.6\sqrt\tht\,\si^2 .
\end{equation}
From \eqref{varlow}, \eqref{varup} and \eqref{k2},
\begin{equation}\label{beta}
\beta\le\frac{28.8\,(\eps+\E p(x_Z))}w+\frac{57.6}{1000}+\frac{18.4\sqrt\tht\,\si^2}{w^2}.
\end{equation}
By assumption $\si^2\le1600\,\tht m^2$, and $w^2=m^2/(400n)$. So the last term is at most $18.4\cdot1600\cdot400\,n\tht^{3/2}$. This is where the index $n^{5/3}$ is used:
\begin{equation}\label{index}
n\tht^{3/2}=n\Bigl(\frac{2n}L\Bigr)^{3/2}\le(4\cdot10^{-6})^{3/2}=8\cdot10^{-9},
\end{equation}
so the last term in \eqref{beta} is at most $0.1$. \emph{Suppose now that $\eps<w/150$.} By \eqref{xz}, $\E p(x_Z)/w\le2\cdot10^{-5}$, and \eqref{beta} gives
\[\beta\le0.192+0.001+0.058+0.1<0.352 .\]

\emph{Part (b), step 2: scaling.} Let $\eta=0.2/\sqrt n$, so that $\eta m=4w$. By \eqref{scale}, $\TV\le0.2/\sqrt2<0.1415$ for the inputs $x$ and $(1+\eta)x$. For each of the two inputs we exclude four events: $\abs{p(x_E)-m}\ge w$; the input is not in $G_0$; $p(x_Z)>w/10$; the input is in $G_0$ and the error of the output is more than $0.75\,w$. Their total probability is at most
\[\gamma\le\beta+0.001+0.0002+\frac\eps{0.75\,w}<0.352+0.0012+0.0089<0.3625 .\]
Otherwise the output for $x$ is less than $m+w+0.1w+0.75w=m+1.85\,w$. For $(1+\eta)x$ it is more than
\[(1+\eta)m-1.1(1+\eta)w-0.75w\ge m+4w-1.32w-0.75w=m+1.93\,w .\]
So $\TV\ge1-2\gamma>0.27$, a contradiction. Hence $\eps\ge w/150=m/(3000\sqrt n)$.
\end{proof}

\section{Proofs for adaptive algorithms}

We start with Theorem \ref{D}, which is needed for the index $n^2$.

\begin{proof}[Proof of Theorem \ref{D}]
We replace $V$ by the support of $X$, a subspace of dimension $r\ge1$. Identify it with $\R^r$ and write $X=u\xi$ with $u$ invertible and $p$ for the norm. Let $l=\E p(X)>0$. If $r\le n$, at most $r$ of the measurements are linearly independent, and \eqref{scale} holds with $r$ in place of $n$; so the following argument applies to this case too. (A rule can then read all of $X$ and has error zero on $V$. So the result shows that \eqref{varcond} cannot hold for $r\le n$.)

Let
\[w=\frac l{20\sqrt n},\qquad \eta=\frac{0.2}{\sqrt n},\qquad \eta\,l=4w .\]
By Chebyshev's inequality and \eqref{varcond}, $\PP(\abs{p(X)-l}\ge w)\le400n\,\Var p(X)/l^2\le\frac14$ and $\PP(p(X)>2l)\le1/1600$. Take a randomized algorithm for $N$ on $F$ with error $e<\infty$ and the rule in \eqref{T1} with $c=2.4\,l/\lambda$. Its error is at most $\eps=2.4\,l\,e/\lambda$ on $\{p\le2.4\,l\}$. This set contains $X$ and $(1+\eta)X$ if $p(X)\le2l$. Suppose $\eps<w/10$. For each of the inputs $X$ and $(1+\eta)X$, except with probability
\[\gamma<0.25+0.001+\frac{\eps}{0.75\,w}<0.25+0.001+0.134=0.385,\]
we have $\abs{p(X)-l}<w$ and the error of the output is at most $0.75\,w$. Then the output for $X$ is less than $l+1.75\,w$, and for $(1+\eta)X$ it is more than $(1+\eta)(l-w)-0.75w\ge l+4w-1.2w-0.75w=l+2.05\,w$. So $\TV\ge1-2\gamma>0.1415$. But $\TV\le0.2/\sqrt2<0.1415$ by \eqref{scale}, a contradiction. Hence $\eps\ge w/10=l/(200\sqrt n)$ and
\[e=\frac{\eps\lambda}{2.4\,l}\ge\frac\lambda{480\sqrt n}\ge\frac\lambda{500\sqrt n}.\]

For $S$ we use \eqref{StoN}: if \eqref{varcond} holds with $2n$ in place of $n$, then $\eran_n(S,F)\ge\frac12\eran_{2n}(N,F)\ge\lambda/(1000\sqrt{2n})\ge\lambda/(1500\sqrt n)$.

For the last statement let $k=\dim V$. In suitable coordinates $\abs x\le p(x)\le d\abs x$ on $\R^k$. Take $X=\xi$. By \eqref{g4}, $\Var p(\xi)\le d^2$. By the Poincar\'e inequality for $\abs\xi$, $(\E p(\xi))^2\ge(\E\abs\xi)^2=k-\Var\abs\xi\ge k-1\ge1600\,d^2n$.
\end{proof}

\begin{proposition}[index of order $n^2$, standard tools]\label{P0}
There are absolute constants $c>0$ and $C$ such that $\eran_n(N,F)\ge c\,n^{-1/2}\,b_{L-1}(F)$ for all nonempty, convex and symmetric $F\subset\BD$, all $n\ge1$ and all integers $L\ge Cn^2$. By \eqref{StoN} the same holds for $S$ with other constants.
\end{proposition}

\begin{proof}
Let $\lambda(\UB\cap V)\subset F$ with $\lambda>0$ and $\dim V=L$, and let $p$ be the norm on $\R^L$ from Section \ref{sec:tools}, in John position: the Euclidean unit ball is the ellipsoid of largest volume in $\{p\le1\}$. Then $p\le\abs\cdot$. So $\xi\mapsto p(\xi)$ is $1$-Lipschitz and $\Var p(\xi)\le1$.

\emph{Orthonormal vectors with large norm} (Dvoretzky--Rogers lemma). By John's theorem there are contact points $u_j$ with $\abs{u_j}=p(u_j)=p^*(u_j)=1$ and weights $c_j>0$ with $\sum_jc_ju_ju_j^\top=I$ and $\sum_jc_j=L$. Suppose $e_1,\dots,e_{i-1}$ are chosen, and let $P_W$ be the projection onto their orthogonal complement $W$. Since $\sum_jc_j\abs{P_Wu_j}^2=L-i+1$, some $j$ has $\abs{P_Wu_j}^2\ge(L-i+1)/L$. Put $e_i=P_Wu_j/\abs{P_Wu_j}$. Then
\[p(e_i)\ge\ip{u_j}{e_i}=\abs{P_Wu_j}\ge\Bigl(\frac{L-i+1}L\Bigr)^{1/2}\ge2^{-1/2}>0.7\qquad\text{for }i\le\tfrac L2+1 .\]
So we get orthonormal $e_1,\dots,e_k$ with $k=\lceil L/2\rceil$ and $p(e_i)\ge0.7$.

\emph{Spikes.} Let the input be $\xi$, and $m$ the median of $p(\xi)$. For every adaptive rule, $\frac1k\sum_i\E\abs{Pe_i}^2\le n/k\le2n/L$. Put $s=\frac12(L/(2n))^{1/2}$.

First let $0.7\,s\ge20\,m$. Take $s_i$ with $s_ip(e_i)=20\,m$, so $s_i\le s$. By \eqref{spike} and Jensen's inequality the average over $i$ of the total variation distances between the runs on $\xi$ and on $\xi+s_ie_i$ is at most $\frac s2(2n/L)^{1/2}=\frac14$. Take the rule in \eqref{T1} with $c=27\,m/\lambda$. It has error at most $\eps=27\,m\,e/\lambda$ on $\{p\le27\,m\}$. By \eqref{g1} and \eqref{g2}, $\PP(p(\xi)>6m)\le1-\Phi(5\cdot0.6744)<1/1000$, so $\xi$ and $\xi+s_ie_i$ are in this set, except with probability at most $1/1000$. As in part (a) of Proposition \ref{main}, except with probability $\gamma\le0.0231+\eps/(4m)$ for each input, the output is at most $9\,m$ for $\xi$ and at least $11\,m$ for $\xi+s_ie_i$. Averaging over $i$, we get $1-2\gamma\le\frac14$, so $\eps\ge1.4\,m$ and $e\ge1.4\,\lambda/27\ge0.05\,\lambda/\sqrt n$.

Now let $0.7\,s<20\,m$. Then $m\ge0.03\,s$ and $\E p(\xi)\ge m/2\ge0.015\,s$. So $(\E p(\xi))^2\ge0.000225\,L/(8n)\ge2\cdot10^{-5}L/n$. For $L\ge Cn^2$ with a suitable $C$ we get $\Var p(\xi)\le1\le(\E p(\xi))^2/(1600n)$, and Theorem \ref{D} gives $e\ge\lambda/(500\sqrt n)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{B}]
We may assume $b_{L-1}(F)>0$. Let $\lambda>0$ and $\dim V=L$ with $\lambda(\UB\cap V)\subset F$, let $p$ be the norm on $\R^L$, and let $e<\infty$ be the error of a randomized algorithm for $N$ on $F$. Take $\de$ from Proposition \ref{main}. The function $l(Q)=\E p(Q^{1/2}\xi)$ is continuous and positive on $\KK_\de$. For each $Q$ we use the rule in \eqref{T1} with
\[c(Q)=\frac{54\,l(Q)}\lambda,\qquad \eps=\frac{54\,l(Q)\,e}\lambda .\]
Its error is at most $\eps$ on $\{p\le54\,l(Q)\}$. Let $Q$ be the matrix from Lemma \ref{pos}. By Markov's and Jensen's inequalities $m\le2\,\E p(x_E)\le2\,l(Q)$. So $G_0=\{p\le27\,m\}$ is contained in this set.

\emph{The inputs are in $G_0$.} By \eqref{g1}, \eqref{g2} and \eqref{xz},
\[\PP(p(x)>6m)\le\PP(p(x_E)>5.9\,m)+\PP(p(x_Z)>0.1\,m)\le1-\Phi(4.9\cdot0.6744)+10^{-5}<\tfrac1{1000}.\]
If $p(x)\le6m$, then $p((1+0.2/\sqrt n)x)\le7.2\,m$, and $p(x+sQ^{1/2}v)\le26\,m$ if $s\si=20\,m$.

\emph{Conclusion.} If $s_0\si\ge20\,m$, take $s=20\,m/\si\le s_0$ in part (a) of Proposition \ref{main}; this gives $\eps\ge1.4\,m$. Otherwise part (b) gives $\eps\ge m/(3000\sqrt n)$. So the second bound holds in both cases. By \eqref{g3} and \eqref{xz}, $l(Q)\le1.6\,m+10^{-6}m$ and $54\,l(Q)<87\,m$. Hence
\[e=\frac{\eps\lambda}{54\,l(Q)}\ge\frac\lambda{3000\cdot87\,\sqrt n}>\frac{3\cdot10^{-6}\,\lambda}{\sqrt n}.\]
Taking the supremum over $\lambda$, we get the bound for $N$.

\emph{From $N$ to $S$.} Use \eqref{StoN} and the bound for $N$ with $2n$ measurements. The index is $\lceil5\cdot10^5(2n)^{5/3}\rceil-1<1.6\cdot10^6\,n^{5/3}\le m$, as $5\cdot10^5\cdot2^{5/3}<1.5875\cdot10^6$. The factor is $3\cdot10^{-6}/(2\sqrt2)>10^{-6}$, and $b_k(F)$ is nonincreasing in $k$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{C}]
\emph{Setting.} First we treat $N$ instead of $S$ and bounded $F$. Let
\[k=\bigl\lceil\tfrac14\cdot5\cdot10^5n^{5/3}\bigr\rceil,\qquad L=4k,\qquad \ro=\ro_{L-1}(F).\]
We may assume $\ro>0$. Then $F$ contains $L$ linearly independent functions, by the proof of Proposition 3.1 of \cite{K}. Let $\Gamma_L(F)$ be the supremum of $\abs{\det(f_j(t_i))_{i,j\le L}}$ over $f_j\in F$ and $t_i\in D$. It is positive and finite. We choose $f_1,\dots,f_L\in F$ and $t_1,\dots,t_L\in D$ with $\abs{\det M}\ge\frac12\Gamma_L(F)$ for $M=(f_j(t_i))_{i,j}$. Let $s_1(M)\ge s_2(M)\ge\dots$ be the singular values of $M$. Lemma 3.2(b) of \cite{K}, with $3k$ and $k$ in place of $N$ and $k$ there, gives
\begin{equation}\label{sing}
s_{3k+1}(M)\ge\Bigl(2\tbinom{4k}k\Bigr)^{-1/k}\ro\ge\frac\ro{2\cdot4\mathrm e}\ge\frac\ro{22},
\end{equation}
where we used $\binom{4k}k\le(4\mathrm e)^k$.

Let $p(x)=\norm{\sum_jx_jf_j}_\infty$, a norm on $\R^L$ with $p(x)\ge\max_i\abs{(Mx)_i}$. By convexity and symmetry $\sum_jx_jf_j\in F$ if $\abs x_1=\sum_j\abs{x_j}\le1$. Let $e<\infty$ be the error of a randomized algorithm for $N$ on $F$. We use the rule in \eqref{T1} with the constant $c=3L$. Its error is at most $\eps=3L\,e$ on $G_0=\{\abs x_1\le3L\}$. Take $\de$ from Proposition \ref{main} and $Q$ from Lemma \ref{pos}.

\emph{The inputs are in $G_0$.} We have $\abs x_1\le\sqrt L\,\abs x$ and $Q\le I$. By Gaussian concentration and $\E\abs\xi\le\sqrt L$, $\PP(\abs\xi>2\sqrt L)\le e^{-L/2}<1/1000$. Moreover $s_0=\sqrt{L/(8n)}\le\sqrt L$. So, if $\abs\xi\le2\sqrt L$, the vectors $x$, $(1+0.2/\sqrt n)x$ and $x+sQ^{1/2}v$ with $s\le s_0$ have Euclidean norm at most $3\sqrt L$ and are in $G_0$.

\emph{Lower bound for $\si$.} Let $P_+$ be the orthogonal projection onto $V_+$. Here $\dim V_+\ge2k$, and $Q=I$ on $V_+$. The trace of $P_+M^\top M$ is at least the sum of the $\dim V_+$ smallest eigenvalues of $M^\top M$. Among these are the ones with the numbers $2k+1,\dots,3k+1$ in decreasing order, and they are at least $(\ro/22)^2$ by \eqref{sing}. So
\[\sum_{i\le L}\abs{P_+M^\top e_i}^2=\tr(P_+M^\top M)\ge k\Bigl(\frac\ro{22}\Bigr)^2=L\Bigl(\frac\ro{44}\Bigr)^2 ,\]
with the unit vectors $e_i$ of $\R^L$. Hence $\abs{P_+M^\top e_i}\ge\ro/44$ for some $i$. The unit vector $v'=P_+M^\top e_i/\abs{P_+M^\top e_i}\in V_+$ satisfies
\begin{equation}\label{sigma}
\si\ge p(Q^{1/2}v')=p(v')\ge\abs{(Mv')_i}=\abs{P_+M^\top e_i}\ge\frac\ro{44}.
\end{equation}

\emph{Conclusion.} If $s_0\si\ge20\,m$, part (a) of Proposition \ref{main} with $s=s_0$ gives $\eps\ge0.07\,s_0\si$. Otherwise $m>s_0\si/20$, and part (b) gives $\eps\ge s_0\si/(60000\sqrt n)$. The second bound is the smaller one, so it holds in both cases. With \eqref{sigma}, $s_0=\sqrt{L/(8n)}$ and $\sqrt L\le710\,n^{5/6}$,
\begin{equation}\label{endC}
e=\frac\eps{3L}\ge\frac{\sqrt{L/(8n)}\;\ro}{44\cdot60000\cdot3L\sqrt n}=\frac\ro{7.92\cdot10^6\sqrt8\;n\sqrt L}\ge\frac\ro{2\cdot10^{10}\,n^{11/6}} .
\end{equation}
So $\ro_{L-1}(F)\le2\cdot10^{10}\,n^{11/6}\,\eran_n(N,F)$ for bounded $F$.

\emph{Unbounded $F$.} Apply this to $F_R=\{f\in F:\norm f_\infty\le R\}$. We have $\eran_n(N,F_R)\le\eran_n(N,F)$, and $\ro_{L-1}(F_R)=\min\{\ro_{L-1}(F),R\}$ by the proof of Proposition 3.1 of \cite{K}. Let $R\to\infty$.

\emph{From $N$ to $S$.} Use the bound for $N$ with $2n$ measurements and \eqref{StoN}. The factor is $2\cdot2\cdot10^{10}\cdot2^{11/6}<1.5\cdot10^{11}$. The index is at most $5\cdot10^5(2n)^{5/3}+3<1.6\cdot10^6\,n^{5/3}\le m$, and $\ro_m(F)$ is nonincreasing in $m$. Finally $\edet_m(S,F)\le\ro_m(F)$ by Proposition 2.2 of \cite{K}.
\end{proof}

\begin{proof}[Proof of Corollary \ref{opt}]
Proposition 6.1 of \cite{K} gives $\edet_m(\OPT,F)\le2\ro_m(F)$, $\eran_m(\OPT,F)\le2\ro_m(F)$ and $\eran_n(S,F)\le\eran_{n-1}(\OPT,F)$ for $n\ge2$. Insert Theorem \ref{C}.
\end{proof}

\section{Classes covered at an index of order \texorpdfstring{$n$}{n}}\label{sec:cons}

In the following cases \eqref{conj} holds for adaptive algorithms, with constants that depend only on the quantities named. In all three we apply the part of Theorem \ref{D} on $S$.
\begin{itemize}
\item \emph{Euclidean sections.} Every class for which the Bernstein balls at index $Cn$ have sections of proportional dimension with distance at most $d$ to a Euclidean space. Here $C$ has to be large in terms of $d$ and of the proportion. An example is the unit ball of the norm $\max\{\abs a,\norm b_\infty\}$ for $(a,b)\in\R^k\times\R^k$, the body in Remark 4.4 of \cite{K}: put $b=0$.
\item \emph{Block norms.} The unit ball of the norm $\max_j(\abs{x_j}/\sqrt s+c'\norm{z_j}_\infty)$ with $c'>0$ and blocks $x_j\in\R^s$, where $s\ge3200n+1$. Put all $z_j=0$ and let the $x_j$ be independent standard Gaussian vectors. The norm is $1/\sqrt s$-Lipschitz, so its variance is at most $1/s$, and its squared mean is at least $(s-1)/s$.
\item \emph{Bounded cotype $2$ constant.} If the spaces spanned by the Bernstein balls have cotype $2$ constants bounded by a number $\tau$, they have Euclidean sections of proportional dimension \cite{FLM}, and the first case applies with $C$ depending on $\tau$. This contains the example with the $1$-norm in Remark 5.8(2) of \cite{K}.
\end{itemize}

\emph{The maximum norm} is covered by our methods only with a logarithm in the index. Let the input be $\xi\in\R^L$ with the norm $\norm\cdot_\infty$, and add a spike $s\,e_i$ with $i$ uniformly random. By \eqref{spike} the average relative entropy is at most $\frac{s^2}2\cdot\frac nL$. The median of $\norm\xi_\infty$ is of order $\sqrt{\log L}$, so a spike of $20$ times this size stays hidden for $L\ge Cn\log(n+1)$. As in the proof of Proposition \ref{P0}, the error on the unit ball of this norm is then even bounded below by an absolute constant.

\section{The open part}\label{sec:open}

The conjecture \eqref{conj} for adaptive algorithms is open, also with $b_{m(n)}$ for some $m(n)=n^{1+o(1)}$. The following remarks describe where our proof stops. They are heuristic and no part of a proof.
\begin{itemize}
\item \emph{A Gaussian prior that does not depend on the algorithm is not enough for our argument.} Take $\max_{j\le K}(\abs{x_j}/\sqrt s+c'\norm{z_j}_\infty)$ with few coordinates in each $z_j$. The $z_j$ are cheap hints on which block is the largest, and an adaptive rule reads them first. Then $\E\ip gh$, the share of the norm that is not seen, is small, in contrast to \eqref{halfA}. The relative fluctuation of the norm is much larger than $1/\sqrt n$, and \eqref{scale} does not help. For this norm one can take $z=0$. Lemma \ref{pos} does this automatically: directions that are read too often get variance $\de$.
\item \emph{Where the index $n^{5/3}$ comes from.} The scaling argument needs $\sd p(x_E)\le c\,m/\sqrt n$. Hidden spikes give $\si\le Cm\,\tht^{1/2}$, and Lemma \ref{reveal}, used up to the degree $\tht^{-1/2}$, gives $\sd p(x_E)\le C\si\,\tht^{1/4}$. Together one needs $\tht^{3/4}\le c\,n^{-1/2}$, which is $L\ge Cn^{5/3}$; see \eqref{index}. If Lemma \ref{reveal} held for the sum of all degrees up to $c/\tht$, the index would be $n^{3/2}$ and the exponent in Theorem \ref{C} would be $\frac74$. That alone would not reach $n^{1+o(1)}$.
\item \emph{Other priors.} For a density proportional to $\exp(-\frac12\abs x^2-\kappa\,p(x))$ in a fixed position, and for a Gaussian vector conditioned on a thin shell $\abs{p-p_0}\le c/\sqrt n$, the hints in the first example still seem to decide which block is the largest.
\end{itemize}
It is also open whether the exponent $2$ of \cite{K} can be lowered for $m$ between $8n$ and the order $n^{5/3}$.

\section{Numerical checks}

The following checks support the text and are no part of a proof. They were made in floating point.
\begin{itemize}
\item The arithmetic of the constants in Theorems \ref{A}, \ref{B} and \ref{C} and in Proposition \ref{main} was recomputed.
\item \emph{Lemma \ref{reveal}} was tested by Monte Carlo simulation for adaptive rules in dimensions $4$ to $6$. For three rules with jumps, the largest ratio of the left side to $\sum_i\ip T{\Pi_{(i)}T}$ over all $T$ was about $1$ for $k=1$, where equality holds, and about $0.5$ for $k=2$.
\item \emph{Lemma \ref{pos}} was tested for a random nonadaptive rule and for a mixture of adaptive rules with jumps, both in dimension $8$ with $n=2$. The iteration gave a matrix $Q$ with the stated properties up to rounding.
\item The share $\frac12$ in \eqref{halfA} was confirmed by simulation for the maximum norm with $n=64$.
\end{itemize}
Theorems \ref{B} and \ref{C} were not tested directly.

\section*{Code}
The programs for the numerical checks are at \url{https://github.com/ssenge/LAIF}, folder \path{laif/randomized-supremum-lower-bounds}. They need numpy and scipy and take a few seconds.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}